\documentclass[11pt]{amsart}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage[hidelinks,pdfstartview={}]{hyperref}
\usepackage{url}
\usepackage{graphicx}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem*{propzero}{Proposition 0}
\newtheorem*{thmone}{Theorem 1}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}
\newcommand{\Z}{\mathbb{Z}}

\newcommand{\R}{\mathbb{R}}

\newcommand{\sgn}{\operatorname{sgn}}

\title[The limit map of perpendicular beams I]{The limit map of perpendicular beams in right triangles I: the integer atlas and
the finite points}
\author{Joshua Boorstein}
\email{josh.boorstein@outlook.com}
\urladdr{https://orcid.org/0009-0007-1291-2321}

\begin{document}

\begin{abstract}
In a right triangle whose acute angle $\alpha$ tends to $0$ inside a continued-fraction panel, the perpendicular billiard
trajectories from a leg have a limit: a reversible piecewise translation $T_G$ of $\Z \times \R$, where $G \in (0, 1)$ is the
position of $\alpha$ in its panel. A finite point is a parameter at which, up to finitely many launches, the leg is covered by
finitely many intervals of launches whose orbits close up with a common itinerary. By a companion paper the finite points
are the limit picture of finite beam partitions at irrational angles: partitions with boundedly many hits per beam
accumulate only at finite points, and the non-degenerate finite points arise as such limits. We prove that every finite
point is a rational $r/q$ with $4 \mid q$ below $\frac12$, and that as $G$ moves off it the continued cells pull apart in
alternating directions, leaving gaps of total length $q\chi$ times the distance moved, for an odd integer $\chi$, as long as
$G$ stays within an explicit distance $1/(qA_*)$ of it, $A_*$ the steepest slope of the cells' constraints. The proof runs
through an integer atlas: the cut points of the leg lie on lines with integer coefficients and non-decreasing slopes, and
every cell is a palindrome. Companion papers show that $T_G$ is made of rooms, pairs of adjacent levels $j$, $j + 1$ that carry, when $(2j + 1)G <
\frac12$, the Aaronson--Keane walk of a rotation, and use the rooms to classify, by a continued-fraction rule, the finite points on the
bottom strip of each scale of the parameter line whose orbits stay at that scale.
\end{abstract}

\maketitle

\section{Introduction}\label{sec:intro}

Let $T$ be a right triangle with right-angle vertex $R$ and acute angle $\alpha$ at the vertex $O$, and let $L_1 = RA$ be
the leg opposite $O$. A billiard trajectory leaving $L_1$ perpendicularly is periodic for almost every starting point
\cite{CHK}, and the periodic ones come in open strips, the \emph{beams} of $L_1$. When $\alpha/\pi$ is irrational there are
infinitely many beams unless $4\cos^2\alpha$ is a unit \cite{BN}, and near every angle $\pi/(2m)$ there are irrational
angles with finitely many \cite{FPA}. Write the angle in continued-fraction coordinates,
\[ x := \frac{2\alpha}{\pi} = \frac{1}{m + G}, \qquad m = \lfloor 1/x \rfloor,\quad G \in [0, 1), \]
and let $m \to \infty$ with $G$ fixed. The triangle degenerates, but the perpendicular billiard has a limit \cite{FPC},
and the limit depends on $G$ alone: it is the map $T_G$ of $\Z \times \R$ given by
\[ T_G(\mu, y) = (\mu', y'), \qquad \mu' = \mu + \sgn y, \quad y' = 2\langle y - \mu'G\rangle - y, \]
where $\langle z \rangle := z - \lfloor z + \frac12 \rfloor$. The formula has a direct billiard reading \cite{FPC}. Unfolded
across copies of the leg around the acute vertex, a perpendicular trajectory in panel $m$ advances by $m + \delta$ sides between
consecutive hits, $\delta \in \Z$. As $m \to \infty$ only the offsets $\delta$ and $G$ survive: $\mu$ becomes the winding of the
trajectory's direction, $y$ its moment about the vertex, and each hit a kick, $y_{\nu+1} - 2y_\nu + y_{\nu-1} = -2\,\sgn y_\nu\,(G -
\delta_{\nu+1})$ (Lemma~\ref{lem:unfold}).
A \emph{launch} is a point $(0, s/2)$, $s \in (0, 1)$, of the
\emph{leg}, and the orbit \emph{folds} when it reaches the set $\{T_G(\mu, y) = (-\mu - \sgn y, y)\}$; this corresponds to the
perpendicular hit that closes a beam. A \emph{cell} is a maximal interval of launches that reach the fold with the same
itinerary, and $G$ is a \emph{finite point} if finitely many cells cover the leg up to finitely many points
(Definition~\ref{def:finite}). Intrinsically, a finite point is a parameter at which $T_G$ is completely periodic on the leg with
finitely many periodic intervals: every launch off a finite set lies on a periodic orbit, and the periods are bounded.
The billiard paper \cite{FPC} proves that the finite points of $T_G$ are the limit picture of
finite beam partitions at irrational angles: finite points that are \emph{non-degenerate} lift to finite partitions in all
large panels (non-degeneracy is recalled after Theorem~1), and
conversely finite partitions with a bounded number of hits per beam accumulate only at finite points of $T_G$.

This paper is about $T_G$ itself, and needs no billiard. We prove that its finite points have a rigid arithmetic and geometry
(Theorem~1), through an integer atlas of the cut points in which every cell is a palindrome (Proposition~0). The companion paper \cite{TGII} shows that the map is made of \emph{rooms}, each, below a
threshold, an Aaronson--Keane walk \cite{AK, AK26}, and in \cite{TGIB} the rooms classify the finite
points that stay in their scale on the bottom strip of every scale $K = -1, 0, 1, \dots$ of the parameter line, by one
continued-fraction rule.

\subsection*{The atlas}
Write $e := 2G$ and follow the orbit of a launch $s$. Each step decides the sign of $y$ and the integer $n$ in $y' = y - 2\mu'G -
2n$; the launches at which a decision is on the edge (\emph{cut points}) are where $y_\nu = 0$ or $y_\nu - \mu_{\nu+1}G \in
\frac12 + \Z$. Over the panel $(G, s) \in (0, 1)^2$ these edges are lines, and the cells are sections of polygons (for the cells of a piecewise isometry in general see
\cite{Goe00}; for a parameter family whose cells are slices of lattice polytopes in phase and parameter space, Schwartz's
``master picture'' for outer billiards on kites \cite{Sch09}). The
following is proved in Sections~\ref{sec:calculus}--\ref{sec:atlas}. The \emph{step word} of an itinerary records, for each step,
its sign $g_{\nu+1} := (-1)^\nu\sgn y_\nu$ and its offset $\delta_{\nu+1} := -\sgn y_\nu\,(n_\nu - n_{\nu-1})$ (the coordinates in
which the billiard sees it, Section~\ref{sec:calculus}).

\begin{propzero}
Let $G \in (0, 1)$ and $e = 2G$.
\begin{enumerate}
\item $T_G$ is reversible \cite{LR98}, $\iota T_G \iota = T_G^{-1}$ with $\iota(\mu, y) := (-\mu - \sgn y, y)$, and a leg orbit that first
reaches the fold at step $\ell - 1$ is periodic of minimal period $2\ell$; $\ell$ is the \emph{closing hit} of its cell.
\item Along a leg orbit, up to the fold, every level $\mu_\nu$ is $\ge 0$.
\item Along a fixed itinerary the cut met at step $\nu$ is, in the coordinates $(e, s)$, the line $s = 2U_\nu e + C$ \textup{(}$y_\nu =
0$\textup{)} or $s = (2U_\nu + \mu_{\nu+1})e + C$ \textup{(}$y_\nu - \mu_{\nu+1}G \in \frac12 + \Z$\textup{)}, where $U_\nu := \mu_1 + \dots +
\mu_\nu$ and $C \in \Z$. So every cut is a line $s = Ae + C$ with $A, C \in \Z$, the slopes $A$ are $\ge 0$ and non-decreasing
along the orbit, and the launches $(e, s)$ that share one closing itinerary form an open convex polygon whose sections $e = 2G$
are the cells.
\item The step word $(g_\nu, \delta_\nu)_{1 \le \nu \le \ell}$ of every cell is a palindrome, and the return $s \mapsto
-2y_{\ell - 1}(s)$ maps the cell onto itself, reversing it.
\end{enumerate}
\end{propzero}

Parts (i) and (iv) are Lemma~\ref{lem:rev} and Theorem~\ref{thm:pal}, parts (ii) and (iii) Lemmas~\ref{lem:atlas}
and~\ref{lem:slope}. Part (iv) holds for an arbitrary table of levels, not only for $\varphi(k) = kG$
(Section~\ref{sec:palindromes}). As $G$ moves, each end of a cell moves along the line of a constraint tight there, and when several
are tight it follows the steepest one on one side and the shallowest on the other. The \emph{kink} of a cell is the spread of
the slopes of the lines tight at its lower end; by (iv) it is the same at its upper end. Figure~\ref{fig:atlas} shows the atlas near one finite point, and Figure~\ref{fig:fp} the leg there.

\begin{figure}[htbp]
\centering
\includegraphics[width=\textwidth]{fig_atlas.pdf}
\caption{The atlas near $G^* = \frac7{40}$: the polygons $P_w$ of Proposition~0(iii) in the panel $(e, s)$, $e = 2G$, drawn
exactly. Left: $\frac14 \le e \le \frac12$, the polygons with closing hit $\ell \le 26$. Right: the box $\frac{17}{50} \le e \le
\frac9{25}$, $\frac35 \le s \le 1$ (the rectangle on the left), with $\ell \le 40$. Grey: every polygon that closes within the cap and
does not meet $e = e^*$; numbers are closing hits, on the polygons wide enough to carry one; white: launches whose orbit has not
closed by hit $26$ (left) or $40$ (right). Every side not on the frame lies on a line $s = Ae + C$ with $A, C \in \Z$ and $A \ge 0$. The
dashed line $e = e^* = \frac7{20}$ meets four polygons, with $\ell = 2, 18, 22, 26$, and their sections are the four cells of
Figure~\ref{fig:fp}. The kinked cells (orange) end at corners of their polygons; the unkinked ones (blue) end inside a side.}
\label{fig:atlas}
\end{figure}

\begin{figure}[htbp]
\centering
\includegraphics[width=0.8\textwidth]{fig_fp.pdf}
\caption{The leg near the finite point $G^* = \frac7{40}$, for $|G - G^*| \le \eta = 1/(qA_*) = \frac1{2960}$
(Corollary~\ref{cor:geom}), drawn exactly from the constraint lines of its four cells. The horizontal coordinate is $e = 2G$,
so the window is $|e - e^*| \le 2\eta$ and the slope $A$ of a line $s = Ae + C$ is its slope in the picture. Dashed: every
constraint line tight at a junction, continued past it and labelled at the right by its slope (the line of slope $40$, which
leaves the frame, at the top left). At the ends of the kinked cell $(\frac7{10}, \frac45)$ the lines have slopes $2, 22$ and
$28, 48$; at the ends of $(\frac9{10}, 1)$, slopes $34, 74$ and $0, 40$; the lower end of each of the other two cells lies on
one line. So the kinks are $20$ and $40$, they sum to $60 = (q/2)\chi$ with $\chi = 3$, and the uncovered length is $2|G -
G^*| \cdot 60$. White: the gaps, each the wedge between the two lines through a junction; they open only at the ends of the
kinked cells, alternately toward larger ($+$) and smaller ($-$) $G$ (Theorem~1). The $s$-axis is broken between $0.03$ and
$0.665$; the lowest cell $(0, \frac7{10})$ starts on the box line $s = 0$ on both sides of $G^*$.}
\label{fig:fp}
\end{figure}


\subsection*{Finite points}

\begin{thmone}
Let $G^*$ be a finite point of $T_G$. Then $G^* = r/q$ is rational, $4 \mid q$, and $G^* < \frac12$. Moreover the leg opens,
as $G$ leaves $G^*$, only at the ends of its kinked cells: each kinked cell opens toward larger $G$ at its lower end and toward
smaller $G$ at its upper end, so read from the bottom of the leg the gaps alternate $+, -, +, -, \dots$, and the leg opens on
both sides of $G^*$. The kinks sum to $(q/2)\chi$ with $\chi$ odd, and at every Farey neighbour $r'/q'$ with $q'$
larger than every slope of a constraint line of the cells the gaps are exactly $\chi$ intervals of the lattice $(1/q')\Z$ on the
leg; and for $0 < |G - G^*| < 1/(qA_*)$, $A_*$ the largest such slope, the part of the leg not covered by the continuations of
the cells of $G^*$ has length $q\chi|G - G^*|$.
\end{thmone}

The gaps are measured against the cells of $G^*$, continued along their atlas cells (Proposition~0(iii)): a launch in a gap is
outside those continuations, not necessarily on an orbit that never closes; at nearby $G$ other cells, of larger closing hit,
may cover parts of the gaps (Figure~\ref{fig:atlas}, right). The neighbourhood is explicit once the cells are known, but no bound
on $A_*$ in terms of $q$ is known in general (Remark~\ref{rem:eta}, Problem~2 of Section~\ref{sec:census}; on the class of
\cite{TGIB} every cell is listed and every closing hit is less than $q$, \cite[Cor.~3.7]{TGIB}), so Theorem~1 does not by itself
decide whether a given $r/q$ is a finite point.

The proof (Sections~\ref{sec:atlas} and~\ref{sec:finitegeom}) runs through one chain. At a finite point the cells are sections of
finitely many polygons; if the leg did not open on some side, a one-sided interval of parameters would consist of finite points,
and it contains rationals of odd denominator, which are never finite points (Lemma~\ref{lem:tgparity}). So the leg opens at a vertex
of the atlas, a meeting point of two integer lines, and $G^*$ is rational. Reversibility pairs the closing cells of a lattice on the
leg, which gives $4 \mid q$. And since the slopes of the cuts never decrease along an orbit (Proposition~0(iii)), the first cut met
at a junction is the shallowest line on both sides of it; this forces the alternation and makes the kinks count lattice intervals.
That nothing lies above $\frac12$ is a walk over a rotation (Proposition~\ref{prop:above}).

Theorem~1 gives necessary conditions; it does not show that finite points exist, and this paper proves no existence theorem.
They do exist. At $G^* = \frac7{40}$ (Figure~\ref{fig:fp}) the leg has the four cells $(0, \frac7{10})$, $(\frac7{10}, \frac45)$,
$(\frac45, \frac9{10})$, $(\frac9{10}, 1)$, with closing hits $2, 18, 22, 26$: the launches of the first cell fold after one step, at
level $1$, and those of the others step up to level $2$ and then alternate between levels $1$ and $2$ until they fold at level $1$;
since $y_\nu$ is affine in $s$ along a fixed itinerary, this can be checked by hand from the formula for $T_G$, one inequality per step
at each end of a cell (Remark~\ref{rem:cert} lists the step words and the constraints tight at the ends). The sequel \cite{TGIB} proves that every $G$ with
\[ \frac1{2G} = [(K + 2)(K + 3) - 1;\, a_1, \dots, a_n], \qquad n \text{ and } a_1 \text{ odd},\ a_2, \dots, a_n \text{ even}, \]
$K = -1, 0, 1, \dots$ (in the expansion whose last digit is at least $2$), is a finite point, with $\chi = 1$ and a single kinked
cell, and that these are all the finite points of the \emph{bottom strip} $(K + 2)(K + 3) - 1 < 1/(2G) < (K + 2)(K + 3)$ of the
scale $K$, the set of $G$ with $(K+1)(K+2) < 1/(2G) < (K+2)(K+3)$, whose cells stay at levels $\le K + 2$.
The thresholds come from the rooms of \cite{TGII}: a launch $s$ climbs straight through room $j$ (levels $j$, $j + 1$) exactly
when $s > 2(j+1)(j+2)G$, so on scale $K$ (with $G < \frac16$ if $K = 0$) the launches above $s_K := 2(K+1)(K+2)G$ climb to room
$K + 1$ and none climbs past it without first walking there \cite[Theorem~1(iii)]{TGII}; and on the bottom strip a climbing launch is tested in room $0$ alone,
which is why the rule reads only the digits after the first \cite{TGIB}. The census of Section~\ref{sec:census} decides
every rational of denominator at most $128$.

\emph{Consequence for the billiard.} By \cite[Thm.~1(3)]{FPC}, if irrational angles $\alpha_j$ in panels $m_j \to \infty$ have
finitely many perpendicular beams, each meeting the leg at most $L$ times, then every accumulation point of their positions
$G_j$ is a finite point of $T_G$. With Theorem~1: such partitions accumulate only at rationals $r/q$ with $4 \mid q$ below
$\frac12$, and near an irrational $G$, near a $G$ whose denominator is not divisible by $4$, or near a $G \in (\frac12, 1)$,
finite partitions in large panels need beams with unboundedly many hits.

In the terms of Theorem~1, a finite point is \emph{non-degenerate} \cite[Def.~4.1]{FPC} if it is in range
(Definition~\ref{def:finite}), one cell, the \emph{gluing} cell, is kinked, with two tight constraints of different slopes at
each end, and every other cell has a single tight constraint at each of its ends inside the leg; the remaining clause is a
second-order condition in the angle, which only the billiard sees. So the conditions on $T_G$ say that one cell carries the whole
kink, as on the class of \cite{TGIB}, where moreover $\chi = 1$.

The nearest dynamical relative of $T_G$ we know is the steep standard map \cite{ADDW18}, a rotation kicked according to
the side of $\frac12$ on which its position lies, with an integer level; it is not $T_G$ in the obvious coordinates. At
irrational angles the unfolding of the triangle is a translation surface of infinite genus \cite{Val09}, outside the reach of the
renormalization available for compact translation surfaces; $T_G$ carries the panel
structure of the perpendicular billiard there, in the limit $m \to \infty$. A renormalization of $T_G$ on scale $-1$, along a
two-step Gauss orbit, is in \cite[\S4]{TGIB}; piecewise isometries whose first-return maps reproduce the family are compared
with the rooms in \cite{TGII}.

\subsection*{Notation}
The parameter appears in several coordinates, one for each tool; all are functions of $G$. So does the state:
\begin{center}\small
\begin{tabular}{lll}
$e = 2G$ & the atlas, the unfolded orbit & \S\S\ref{sec:calculus}--\ref{sec:finitegeom} \\[3pt]
$(\mu, y)$ & a state of $T_G$: level and position & \S\ref{sec:calculus} \\
$(k_1, k_2, p)$ & the unfolded orbit, position $p = \pm 2y$ & \S\S\ref{sec:calculus}--\ref{sec:finitegeom} \\[3pt]
$G^* = r/q$ & a finite point, in lowest terms & \S\S\ref{sec:atlas}, \ref{sec:finitegeom} \\
$\varpi$ & the lattice step $1/q$ or $1/(2q)$ & \S\ref{sec:atlas}
\end{tabular}
\end{center}
A launch is a point $s \in (0, 1)$ of the leg; it is the state $(0, s/2)$ of $T_G$.
There is one clock: the state after $\nu$ steps of $T_G$, $X_\nu = (\mu_\nu, y_\nu)$, is the state at \emph{hit} $\nu$ of the
unfolded orbit (Lemma~\ref{lem:unfold}), and an orbit whose state $X_{\ell - 1}$ lies on the fold closes at hit $\ell$, its closing
hit. The unfolded orbit carries the proofs of the palindromes (Section~\ref{sec:palindromes}), of the integer lines
(Lemma~\ref{lem:atlas}) and of Proposition~\ref{prop:above}; the statements, the slopes (Lemma~\ref{lem:slope}) and the parity
lemma use $(\mu, y)$; and the atlas lives in the panel $(e, s)$.

\subsection*{Organisation}
Section~\ref{sec:calculus} defines $T_G$, its cells and finite points, and its unfolded orbit, and proves Proposition~0(i).
Section~\ref{sec:palindromes} proves that every cell is a palindrome, Proposition~0(iv). Sections~\ref{sec:atlas}
and~\ref{sec:finitegeom} prove Proposition~0(ii), (iii) and Theorem~1. Section~\ref{sec:census} reports the census of finite points and
lists open problems. The numerical statements, in
Section~\ref{sec:census} and in remarks, are measurements; no proof depends on a computation. The programs that produce them
are deposited at \url{https://github.com/josh-boorstein/billiards}, directory \texttt{tg\_limit\_map/}, release v1.9, archived at
Zenodo as \href{https://doi.org/10.5281/zenodo.25126579}{doi:10.5281/zenodo.25126579}.

\section{The map}\label{sec:calculus}

Fix $G \in (0, 1)$. Let $\langle z \rangle := z - \lfloor z + \frac12 \rfloor \in [-\frac12, \frac12)$.

\begin{definition}[The limit map]\label{def:TG}
$T_G : \Z \times \R \to \Z \times \R$, $T_G(\mu, y) := (\mu', y')$ with
\[ \mu' := \mu + \sgn y, \qquad y' := 2\langle y - \mu' G \rangle - y = y - 2\mu' G - 2n, \quad n := \lfloor y - \mu'G + \tfrac12
\rfloor, \]
with $\sgn 0 := -1$, so that the level always changes by $\pm 1$. We call $\mu$ the \emph{level} and $y$ the \emph{position}. The \emph{leg} is the set of launches $(0, s/2)$, $s \in (0, 1)$,
and the \emph{fold} is the set $\{(\mu, y) : T_G(\mu, y) = (-\mu - \sgn y, y)\}$.
\end{definition}

A reading aid: along an orbit, $y_{\nu+1} - 2y_\nu + y_{\nu-1} = -2G\,\sgn y_\nu - 2(n_\nu - n_{\nu-1})$. As long as the integer
$n$ does not change this is a particle in the potential $2G|y|$, kicked by $-2G\sgn y$ at each step, with $\mu$ its momentum
in units of $2G$; a launch is the particle at rest, and the fold is the particle at rest again with momentum $0$ after the
step. A change of $n$ is an extra kick in $2\Z$ that keeps $|y' + y| < 1$. Nothing below depends on
this picture.

Write $T_G(\mu, y) = (\mu', y - 2c)$, where $\mu' = \mu + \sgn y$ and $c$ is the point of $\mu'G + \Z$ with $y - c \in
[-\frac12, \frac12)$ (the \emph{label} of the step), and put $\iota(\mu, y) := (-\mu - \sgn y, y)$.

\begin{lemma}\label{lem:rev}
$\iota$ is an involution and $\iota T_G \iota = T_G^{-1}$. The set $\operatorname{Fix}(T_G \iota)$ is $\{0\} \times [-\frac12, \frac12)$, which
contains the leg, and $\operatorname{Fix}(\iota T_G)$ is the fold. If the orbit $X_k := T_G^k(X_0)$ of a leg point first meets the
fold at $k = \ell - 1$, then $X_{\ell + i} = \iota X_{\ell - 1 - i}$ for all $i$, and the orbit is periodic of minimal period
$2\ell$.
\end{lemma}

\begin{proof}
$\iota$ preserves $y$ and $\iota^2 = \mathrm{id}$. Since $T_G$ raises the level of $\iota(\mu, y) = (-\mu - \sgn y, y)$ by $\sgn y$,
$T_G \iota(\mu, y) = (-\mu, y - 2d)$ with $d \in -\mu G + \Z$, $y - d \in [-\frac12, \frac12)$. Applying $T_G \iota$ again gives
$(\mu, y - 2d - 2d_1)$ with $d_1 \in \mu G + \Z$ and $(y - 2d) - d_1 \in [-\frac12, \frac12)$; $d_1 = -d$ qualifies, so
$(T_G \iota)^2 = \mathrm{id}$ and $T_G = (T_G \iota)\iota$ is a bijection with inverse $\iota(T_G \iota) = \iota T_G \iota$. The fixed points of $T_G \iota$
are those with $\mu = 0$, $d = 0$, and $\operatorname{Fix}(\iota T_G)$ is the fold by definition. From $T_G \iota X_0 = X_0$ and $\iota
T_G^k = T_G^{-k} \iota$ we get $\iota X_k = X_{-k-1}$. Hence $X_k$ is on the fold iff $\iota X_{k+1} = X_k$ iff $X_{-k-2} = X_k$, i.e.\
iff the minimal period $P$ divides $2k + 2$. If $P$ were odd, $k_0 = (P - 1)/2$ would give $\iota X_{k_0} = X_{-k_0-1} = X_{k_0}$, which is impossible: $\iota(\mu, y) = (\mu, y)$
would need $2\mu = -\sgn y = \pm 1$. So $P$ is even; if the first such $k$
is $\ell - 1$, then $P = 2\ell$, and $X_{\ell + i} = X_{-\ell + i} = \iota X_{\ell - 1 - i}$.
\end{proof}

So a launch is at rest (it lies in $\operatorname{Fix}(T_G\iota)$), and a leg orbit that reaches the fold retraces itself.

\begin{definition}\label{def:finite}
The \emph{itinerary} of a launch $s$ is the sequence $(\sgn y_\nu, n_\nu)$ up to the first visit to the fold. A \emph{cell}
is a maximal open interval of launches $s$ that reach the fold with the same itinerary, and $G$ is a \emph{finite point} if
finitely many cells cover $(0, 1)$ up to finitely many points. For $K \ge -1$ a cell \emph{stays at scale $K$} if $|\mu_\nu| \le
K + 2$ along it; it \emph{stays} if it stays at scale $-1$, i.e.\ $|\mu_\nu| \le 1$ (the \emph{first pair} of levels). A cell is
\emph{in range} if each of its steps has $\delta_{\nu+1} := -\sgn y_\nu\,(n_\nu - n_{\nu-1}) \le 0$, with $n_{-1} := 0$; a finite
point is in range if all its cells are.
\end{definition}

\subsection{The unfolded orbit}
The proofs of Section~\ref{sec:palindromes} and of Proposition~\ref{prop:above} (and of \cite{TGIB}) run in coordinates in which the sign
of the position is unfolded at odd steps. Put $e := 2G \in (0, 2)$.

\begin{definition}[The unfolded orbit]\label{def:calc}
A state is $(k_1, k_2, p) \in \Z \times 2\Z \times \R$; the launch is $(0, 0, s)$. From $(k_1, k_2, p)$ with $p \ne 0$ put $g :=
\sgn p$, $k_1' := -k_1 + g$, and let $\delta \in \Z$ be the integer for which
\[ t' := -p + k_1' e + k_2' \in (-1, 1), \qquad k_2' := -k_2 - 2g\delta; \]
the next state is $(k_1', k_2', p')$ with $p' := -p + 2(k_1' e + k_2')$, so that $t' = (p' - p)/2$. The orbit \emph{closes} at
the first hit with $k_1 = k_2 = 0$. A step reflects $p$ in the point $k_1'e + k_2'$ of $k_1'e + 2\Z$ nearest to it. Cells and
finite points are defined as in Definition~\ref{def:finite}, with the step word $(g, \delta)$ as the itinerary.
\end{definition}

Changing $\delta$ by one moves $t'$ by $2$, so $\delta$ is unique off the launches at which some $t' = \pm1$ (an
\emph{$A$-graze}) or some $p = 0$ (an \emph{$O$-graze}): finitely many up to each hit, countably many in all. We call these
the \emph{cut points}, and the conditions $|t'| < 1$ (the \emph{rounding constraint} of a step: $k_2'$ rounds $p - k_1'e$
to the nearest point of $2\Z$) and $\sgn p = g$ (its \emph{sign constraint}) along an itinerary its \emph{constraints}. (The names come
from the billiard, where Definition~\ref{def:calc} is the limit $\alpha \to 0$ of the recursion of a trajectory in a polygon
whose sides are copies of the leg, $p$ its moment about the centre and $k_1$ the winding of its direction, and a graze is a
trajectory through the vertex $A$ or $O$ \cite{FPC}; we use none of this.)

\begin{lemma}[The unfolded orbit]\label{lem:unfold}
Let $e = 2G \in (0, 2)$ and let $s \in (0, 1)$ be off the cut sets. Along the orbit of Definition~\ref{def:calc} from $(0, 0,
s)$ and the $T_G$-orbit of $(0, s/2)$, for every $\nu$ up to closure,
\begin{gather*} \mu_\nu = (-1)^{\nu+1}k_{1,\nu}, \qquad y_\nu = (-1)^\nu p_\nu/2, \\ k_{2,\nu+1} = (-1)^\nu\, 2n_\nu,
\qquad y_{\nu+1} + y_\nu = (-1)^{\nu+1} t'_{\nu+1}. \end{gather*}
The cut sets agree \textup{(}$p = 0 \Leftrightarrow y = 0$; $t' = \pm1 \Leftrightarrow y_\nu - \mu_{\nu+1}G \in \frac12 +
\Z$\textup{)}, and the unfolded orbit closes at hit $\ell$ if and only if the $T_G$-orbit first reaches the fold at step $\ell -
1$, if and only if it is periodic of minimal period $2\ell$. Hence the cells of Definition~\ref{def:calc} at $e$ are the cells of
$T_G$ at $G = e/2$, with the itineraries related by $g_{\nu+1} = (-1)^\nu\sgn y_\nu$ and $\delta_{\nu+1} = -\sgn y_\nu\,(n_\nu -
n_{\nu-1})$, and the two have the same finite points. Each step is the kick
\[ y_{\nu+1} - 2y_\nu + y_{\nu-1} = -2\,\sgn y_\nu\,(G - \delta_{\nu+1}). \]
\end{lemma}

\begin{proof}
Induction on $\nu$; at $\nu = 0$ both sides are $(0, s/2)$. \emph{Level:} $\sgn y_\nu = (-1)^\nu g$, so $\mu_{\nu+1} =
(-1)^\nu(-k_1 + g) = \mu_\nu + \sgn y_\nu$. \emph{Position:} $y_{\nu+1} = (-1)^{\nu+1}(-p_\nu/2 + k_1' e + k_2') = y_\nu -
2\mu_{\nu+1}G + (-1)^{\nu+1}k_2'$, using $(-1)^{\nu+1}k_1' = -\mu_{\nu+1}$ and $e = 2G$. \emph{Integer:} as $\delta$ runs
over $\Z$, $(-1)^{\nu+1}k_2'$ runs over $2\Z$, and $y_{\nu+1} + y_\nu = (-1)^{\nu+1}(p' - p)/2 = (-1)^{\nu+1}t'$. So both
systems choose the even integer $-2n$ that puts $2(y_\nu - \mu_{\nu+1}G) - 2n$ in $(-1, 1)$; it is unique off the cut set,
so the choices agree. The cut sets are read off the last two identities. \emph{Closure:} $k_1' = k_2' = 0$ if and only if
$\mu_{\nu+1} = 0$ and $n_\nu = 0$, if and only if $T_G(X_\nu) = \iota(X_\nu)$, i.e.\ $X_\nu$ is on the fold. By Lemma~\ref{lem:rev} a
leg orbit whose first fold is at step $\ell - 1$ has minimal period $2\ell$, and conversely a periodic leg orbit of minimal
period $P$ (even, by Lemma~\ref{lem:rev}) folds first at step $P/2 - 1$. The second half of the orbit is the reflection
of the first under $\iota$, so the itineraries determine each other and the cells agree. The kick form follows from the
identity for $k_2$, which gives $n_\nu - n_{\nu-1} = -\sgn y_\nu\,\delta_{\nu+1}$.
\end{proof}

So the momentum of the reading aid is $\pm k_1$, a run of steps with $\delta = 0$ is a stretch of free motion of the
particle, and a cell is in range if and only if every step of its unfolded orbit has $\delta \le 0$.


\section{Palindromes}\label{sec:palindromes}

Every cell of $T_G$ is \emph{palindromic}: its step word $(g_\nu, \delta_\nu)$ reads the same backwards, and the return to
the leg reverses it in place. The reason has nothing to do with the arithmetic of $G$: it holds for an arbitrary table of
levels. (In the billiard this is what makes a beam close on itself \cite{FPC}.)
Reversibility alone sends a cell with word $w$ onto the cell with word $w^{\mathrm{rev}}$; what has to be shown is that these are
the same cell. The return to the leg is built from two \emph{in-place piece reversals} (below), maps that reflect each of their
blocks onto itself, and a Euclid-type step (Lemma~\ref{lem:TR}) cuts the last block off the interval while replacing the two maps
by two such maps on a shorter interval with the same return. When one map is left the return is that map, which reflects each block,
hence each cell, onto itself. A map that reflects a cell onto itself has a fixed point in it, and the orbit of the fixed point
retraces itself, so the word is a palindrome. The reversal (Corollary~\ref{cor:reversal}) is used in Section~\ref{sec:finitegeom},
where it makes the kink of a cell the same at both of its ends, and in \cite{TGIB}.

\subsection{In-place reversals}
An \emph{in-place piece reversal} (IPR) of an interval $X$ is a map that cuts $X$ into open blocks, up to their endpoints,
and reflects each block onto itself. For a level table $\varphi : \Z \to \R$ with $\varphi(0) = 0$, let $\beta_k$ be the
IPR of $\R$ with blocks $(c - 1, c + 1)$, $c \in \varphi(k) + 2\Z$. The \emph{$\varphi$-calculus} has states $(k_1, k_2, p)$
and the step
\[ k_1' := -k_1 + \sgn p, \qquad p' := \beta_{k_1'}(p), \qquad k_2' := c - \varphi(k_1'), \]
where $c$ is the centre of the block used,
launched at $(0, 0, s)$, $s \in (0, 1)$, and closing at the first step with $k_1' = k_2' = 0$. With $\varphi(k) = ke$ it is
the unfolded orbit of Definition~\ref{def:calc}, where $c = k_1'e + k_2'$ and $t' = c - p$.

\begin{lemma}[Euclid step]\label{lem:TR}
Let $0 < d < L$, $L = kd + r$ with $0 \le r < d$, let $\rho(x) := L - x$ on $(0, L)$ and $\rho'$ the reflection of $(d, L)$
onto itself. For $u \in (0, d)$ apply $\rho, \rho', \rho, \dots$ and stop on landing in $(0, d)$ after a $\rho$-step. The
landing point is $r - u$ for $u \in (0, r)$ and $r + d - u$ for $u \in (r, d)$.
\end{lemma}

\begin{proof}
After $j$ steps $\rho'$ the point is $u + jd$, and the next $\rho$ sends it to $L - jd - u$; the walk stops at the first $j$
with $L - jd - u < d$, which is $j = k$ for $u < r$ and $j = k - 1$ for $u > r$.
\end{proof}

\begin{lemma}[Meander closure]\label{lem:meander}
Let $\Phi$, $\Psi$ be IPRs of a bounded interval $X$ and $E$ a block of $\Phi$. For $u \in E$ apply $\Psi, \Phi, \Psi, \Phi, \dots$ and stop on
landing in $E$ after a $\Psi$-step; let $\sigma_E(u)$ be the landing point, the \emph{itinerary} of $u$ the sequence of blocks
used, and its \emph{cell} the maximal interval of launches with the same itinerary. Then $\sigma_E$ maps every cell onto
itself, reversing it. Consequently every itinerary is a palindrome, and $\sigma_E$ is again an IPR (with finitely many blocks when the endpoints are
integers).
\end{lemma}

\begin{proof}
\emph{Why the palindrome follows.} On a cell $\sigma_E$ is an odd composition of reflections, $u \mapsto c - u$, with $c/2$
in the cell. The path $x_0 = c/2$, $x_1 = Bx_0$, \dots, $x_{2n-1} = c/2$ satisfies $x_{2n-1-i} = x_i$ (apply the involutions
backwards from $x_{2n-1} = x_0$), so the blocks are visited symmetrically.

\emph{Integer endpoints}, by induction on $|X|$. Write $X = (x_0, L)$, and let $P = (a, L)$ and $Q = (b, L)$ be the last
blocks of $\Phi$ and $\Psi$. If $\Phi$ has the single block $E$, then $\sigma_E = \Psi$ and its cells are the blocks of $\Psi$. Otherwise,
if $E \ne P$, we remove the right end without touching $E$:
(i) if $a = b$, then $P = Q$ is invariant under both maps and disjoint from $E$; delete it.
(ii) If $b > a$, an orbit enters $Q$ only by $\Phi$, and inside $P$ it runs $\Phi, \Psi, \Phi, \dots$ until $\Phi$ lands in $(a, b)$:
this is Lemma~\ref{lem:TR} on $P$ with $\rho = \Phi|_P$, $\rho' = \Psi|_Q$, and its $\Psi$-steps land in $Q$, which misses $E$.
Replace $X$ by $(x_0, b)$, $\Psi$ by $\Psi$ without $Q$, and $\Phi$ by $\Phi$ without $P$ together with the two reversals of
Lemma~\ref{lem:TR} on $(a, a + r)$ and $(a + r, b)$, $r := (L - a) \bmod (b - a)$. This is again a pair of IPRs with $E$ a
block of $\Phi$, the same $\sigma_E$, and itineraries in bijection (each reversal of Lemma~\ref{lem:TR} expands to a fixed
word), hence the same cells.
(iii) If $a > b$, the same with the roles of $\Phi$ and $\Psi$ exchanged: the orbit enters $P$ only by $\Psi$, runs $\Psi, \Phi, \Psi, \dots$
until $\Psi$ lands in $(b, a)$, and its landings in $P$ miss $E$.
If $E = P$ but $E$ is not also the first block of $\Phi$, reflect $X$ end to end and apply the above. Each step shortens $X$ by a
positive integer.

\emph{Real endpoints.} Fix the block pattern and an itinerary $w$. The pairs (launch, block endpoints) realising $w$ form an
open convex polyhedron $\Pi_w$, since every orbit point is affine in them and every constraint is strict, and running the path
backwards maps $\Pi_w$ affinely onto $\Pi_{w^{\mathrm{rev}}}$. If $w \ne w^{\mathrm{rev}}$ the two are disjoint, so no launch
realising $w$ is fixed by the backwards map, which is $\sigma_E$. Take a rational point of $\Pi_w$ and scale it to integers,
which changes no itinerary: by the integer case $\sigma_E$ reverses the cell of its launch in place, so it fixes the midpoint
of that cell, a launch realising $w$. Hence $w = w^{\mathrm{rev}}$: $w$ is a palindrome, and the backwards map is an orientation-reversing affine
involution of each cell.
\end{proof}

\begin{remark}
The palindrome itself is an instance of a theorem on languages of interval exchanges. Doubling $X$ to $(0, 2L)$ and putting
$\Phi$ on $(0, L)$ and the conjugate of $\Psi$ by $y \mapsto 2L - y$ on $(L, 2L)$, then composing with $y \mapsto 2L - y$, gives an
interval exchange with symmetric permutation whose square restricts to $BA$ on $X$; the itineraries above are its
complete first returns to the letter $E$, which are palindromes by \cite[Lemma~11]{FZ25}. The proof above is direct and also
gives that the cells are reversed in place, which is what Theorem~\ref{thm:pal} uses. Lemma~\ref{lem:TR} is the Euclidean
step in reflection form; compare the perpendicular beams of \cite[Thm.~1]{Tro05}, which are symmetric for the same reason.
\end{remark}

\subsection{Every cell is palindromic}

\begin{theorem}\label{thm:pal}
Let $\varphi : \Z \to \R$ with $\varphi(0) = 0$. In the $\varphi$-calculus every closing cell $C$ of launches has a
palindromic itinerary $(g_\nu, \delta_\nu)_{1 \le \nu \le \ell}$, the pairs after the hits satisfy $(k_{1,\ell-\nu},
k_{2,\ell-\nu}) = (k_{1,\nu}, k_{2,\nu})$ for $0 \le \nu \le \ell$, and $s \mapsto p_{\ell-1}(s)$ maps $C$ onto itself, reversing it. In
particular this holds for every cell of $T_G$, at every $G \in (0, 1)$.
\end{theorem}

\begin{proof}
\emph{Regions.} Exactly one block of each $\beta_k$ contains $0$ (its \emph{central} block), unless $\varphi(k) \in 1 + 2\Z$;
every other block preserves the sign of $p$. While $\sgn p$ is constant the step alternates between two lines $k$ and
$-k + \sgn p$. Put $l_j := (-1)^{j+1}j$ ($0, 1, -2, 3, \dots$) and let the region $R^{(j)}$ be the half-line $(-1)^j p > 0$
with the two lines $l_j$, $l_{j+1}$. An orbit alternates the two lines of its region and changes region only through a
central block: through that of $l_{j+1}$ from $R^{(j)}$ up to $R^{(j+1)}$, through that of $l_j$ down to $R^{(j-1)}$. The
\emph{gate} $E_j$ is the part of the central block of $l_j$ in $R^{(j)}$ that $\beta_{l_j}$ maps across $0$. Below $R^{(0)}$
one can only go through $E_0 = (0, 1)$, the central block of line $0$, i.e.\ by closing. So the orbit of a launch $s$ enters
$R^{(0)}$ through $E_0$, applies line $1$ first, and closes on landing in $E_0$ after a line-$1$ step, at the point
$p_{\ell-1}(s)$.

\emph{Collapse from the top.} Fix an itinerary $w$. The $\varphi$-step is reversible: each $\beta_k$ is an involution and
$k_1$ is recovered from the sign of $p$, so from $p_{\ell-1}(s)$ the orbit retraces $w$ backwards. Hence the convexity argument
in the proof of Lemma~\ref{lem:meander} applies to the pairs (launch, table $\varphi$) realising $w$, and it suffices to treat
rational $\varphi$. Let $M$ be the highest region $w$ visits. In each region the orbits following $w$ stay in a bounded
interval, and blocks that $w$ does not use can be redefined without changing anything along $w$. So we replace, in each
region $R^{(j)}$, $j \le M$, all blocks of $\beta_{l_j}$ and $\beta_{l_{j+1}}$ beyond some point $\pm L_j$ past the orbit by
blocks ending at $\pm L_j$, and in $R^{(M)}$ we replace the central block of $l_{M+1}$ by blocks that keep the sign of $p$
(closing the upper gate). On the half-line of $R^{(j)}$ the central block $(c - 1, c + 1)$ of $l_j$ splits into the part that
$\beta_{l_j}$ maps to itself (an interval with endpoint $0$, reflected about $c$; empty if $c$ is on the other side of $0$) and
the gate $E_j$; we treat $E_j$ as a block of $\Phi$, whose action on it is irrelevant since the walk starts there and stops on
landing there. After scaling, each region is a bounded interval carrying two IPRs with integer endpoints. In $R^{(M)}$ apply
Lemma~\ref{lem:meander} with $\Phi := \beta_{l_M}$, $\Psi := \beta_{l_{M+1}}$ and $E := E_M$: the first-exit map $\sigma_M$ reverses
each of its cells in place. In $R^{(M-1)}$, a step from the gate part $E'$ of line $l_M$ crosses into $E_M$, makes the
excursion in $R^{(M)}$ and crosses back, so its effective map on $E'$ is $\beta\sigma_M\beta$, $\beta$ the reflection in the
central block, which is again an IPR. Replacing $\beta_{l_M}$ on $E'$ by it, the dynamics in $R^{(M-1)}$ alternates two IPRs,
and itineraries correspond (an effective block expands to a fixed excursion word, itself a palindrome). Descending to
$R^{(0)}$, Lemma~\ref{lem:meander} with $\Phi = \beta_0$, $E = E_0$ and $\Psi$ the effective line $1$ shows that $s \mapsto
p_{\ell-1}(s)$ reverses each leg cell in place and the block word is a palindrome; as the block used at hit $\nu$, $1 \le \nu \le \ell - 1$,
is the block of line $k_{1,\nu}$ centred at $\varphi(k_{1,\nu}) + k_{2,\nu}$, and the line is fixed by the parity of $\nu$ (in each
region the walk alternates two lines, and $\ell$ is even), the pairs $(k_{1,\nu}, k_{2,\nu})$ read the same backwards. Finally, with $(k_{1,\nu}, k_{2,\nu})$ the
levels after hit $\nu$, $g_\nu = k_{1,\nu} + k_{1,\nu-1}$ and $\delta_\nu = -(k_{2,\nu} + k_{2,\nu-1})/(2g_\nu)$, with
$(k_{1,0}, k_{2,0}) = (k_{1,\ell}, k_{2,\ell}) = (0, 0)$, so the step word is a palindrome too.
The last sentence is Lemma~\ref{lem:unfold}.
\end{proof}

The launch interval matters: launches in $(1, 2)$ sit in a block of $\beta_0$ rather than in a gate, and their cells are
in general not palindromic. For cells that never leave the first pair of levels and $G < \frac12$, the cell reflection of the
Aaronson--Keane walk \cite[Cor.~6.2]{AK26}, read through the first pair \cite[Thm.~1(ii)]{TGII}, gives a second proof.
The two arguments are not redundant: Theorem~\ref{thm:pal}
concerns the cells of $T_G$, while the rooms of \cite{TGII} need the reflection also at virtual states, which are not launches
of $T_G$, and at every rotation number.

The reversal acts on the constraints as well. Along a fixed closing itinerary put $x_\nu := k_{1,\nu}e + k_{2,\nu}$, the point in
which hit $\nu$ reflects, so that $p_\nu = -p_{\nu-1} + 2x_\nu$ and $t_\nu := (p_\nu - p_{\nu-1})/2 = x_\nu - p_{\nu-1}$; read along
the itinerary, $p_\nu$ and $t_\nu$ are affine functions of the launch $s$ with $s$-coefficients $\pm1$, and the constraints of hit
$\nu$ are $|t_\nu| < 1$ and $\sgn p_{\nu-1} = g_\nu$.

\begin{corollary}[Reversal]\label{cor:reversal}
Let $C$ be a closing cell of $T_G$ with closing hit $\ell$. Along its itinerary $\hat c := p_{\ell-1}(s) + s$ is a constant, and
\begin{gather*} p_{\ell-1-\nu}(\hat c - s) = p_\nu(s) \quad (0 \le \nu \le \ell - 1), \\ t_{\ell-\nu}(\hat c - s) = -t_\nu(s) \quad
(1 \le \nu \le \ell - 1), \qquad t_\ell(s) = s - \hat c. \end{gather*}
So at $\hat c - s$ the rounding constraint of hit $\ell - \nu$ \textup{(}$1 \le \nu \le \ell - 1$\textup{)} is that of hit $\nu$ at $s$,
the sign constraint of hit $\ell + 1 - \nu$ \textup{(}$1 \le \nu \le \ell$\textup{)} is that of hit $\nu$ at $s$, and the edge $s >
\hat c - 1$ of the rounding constraint of hit $\ell$ is the edge $s < 1$ of the box \textup{(}its other edge, $s < \hat c + 1$, holds on $C$, where
$p_{\ell-1} > 0$\textup{)}. The map $s \mapsto \hat c - s = p_{\ell-1}(s)$ is the reversal of $C$ of Theorem~\ref{thm:pal}, and it
exchanges the lines of the constraints tight at the two ends of $C$, the box lines included.
\end{corollary}

\begin{proof}
By Theorem~\ref{thm:pal}, $x_{\ell-\nu} = x_\nu$ for $0 \le \nu \le \ell$, with $x_0 = x_\ell = 0$. Since $p_0 = s$ and each step changes
the sign of the $s$-coefficient, and $\ell$ is even ($k_1' = -k_1 \pm 1$ changes the parity of $k_1$ at every hit, and $k_{1,0} =
k_{1,\ell} = 0$), $p_{\ell-1}(s) = -s + \hat c$. Put $p'_\nu(s) := p_{\ell-1-\nu}(\hat c - s)$. Then $p'_0(s) = s$ and $p'_{\nu-1}(s) =
p_{\ell-\nu}(\hat c - s) = -p_{\ell-\nu-1}(\hat c - s) + 2x_{\ell-\nu} = -p'_\nu(s) + 2x_\nu$, so $p'$ satisfies the recursion of $p$,
and $p' = p$. Hence $t_{\ell-\nu}(\hat c - s) = (p'_{\nu-1}(s) - p'_\nu(s))/2 = -t_\nu(s)$, and $t_\ell(s) = x_\ell - p_{\ell-1}(s) = s
- \hat c$. The sign constraint of hit $\ell + 1 - \nu$ at $\hat c - s$ reads $\sgn p_{\ell-\nu}(\hat c - s) = \sgn p_{\nu-1}(s)$ against
$g_{\ell+1-\nu} = g_\nu$. Finally $|t_\ell(\hat c - s)| < 1$ is $-1 < -s < 1$, whose edge $s < 1$ is the box edge; the box edge $s >
0$ is the sign constraint $p_0 = s > 0$ of hit $1$, paired above with that of hit $\ell$. On $C$, $p_{\ell - 1}(s) = \hat c - s > 0$.
\end{proof}

\section{The atlas and the arithmetic of finite points}\label{sec:atlas}

We now let $G$ vary. Put $e := 2G$ and regard a launch as a point $(e, s)$ of the panel $(0, 2) \times (0, 1)$.

\begin{lemma}[Integer lines]\label{lem:atlas}
Fix a closing itinerary $w$. Along the unfolded orbit following $w$, $p_\nu = a_\nu e + b_\nu s + c_\nu$ with $b_\nu = (-1)^\nu$,
$a_\nu \in 2\Z$ and $c_\nu \in 4\Z$. Every constraint of $w$, solved for $s$, is a strict inequality between $s$ and $Ae + C$ with
$A, C \in \Z$: for a sign constraint $\sgn p_\nu = g_{\nu+1}$, $A \in 2\Z$ and $C \in 4\Z$; for the rounding constraint of a step to
the level $k_1'$, $A \equiv k_1' \pmod 2$ and $C$ is odd. Hence the set $P_w$ of launches $(e, s)$ whose orbit follows $w$ up to
closure is an open convex polygon; for each $e$ its section $P_w \cap \{e\} \times (0, 1)$, if non-empty, is the cell of $T_{e/2}$
with itinerary $w$; and two distinct lines among the lines of constraints and the box lines $s = 0$, $s = 1$ meet only at a point
with rational $e$.
\end{lemma}

\begin{proof}
The launch is $(a, b, c) = (0, 1, 0)$, and $p' = -p + 2(k_1'e + k_2')$ gives $a' = -a + 2k_1'$, $b' = -b$, $c' = -c + 2k_2'$;
as $k_2' \in 2\Z$, always $b = \pm1$, $a \in 2\Z$ and $c \in 4\Z$. The sign constraint is $p_\nu \gtrless 0$, i.e.\ $s \gtrless -(a_\nu e
+ c_\nu)/b_\nu$, which has $A = -a_\nu/b_\nu \in 2\Z$ and $C = -c_\nu/b_\nu \in 4\Z$. The rounding constraint of the step from $p = ae + bs
+ c$ is $|t'| < 1$ with $t' = (k_1' - a)e - bs - c + k_2'$, whose edges $t' = \pm1$ are $s = b((k_1' - a)e - c + k_2' \mp 1)$:
$A = b(k_1' - a) \equiv k_1'$ and $C = b(k_2' - c \mp 1)$ is odd. Finitely many strict affine inequalities, with the box $0 < s <
1$, cut out an open convex polygon. At fixed $e$ the set of launches with itinerary $w$ is its section, an open interval, and
every interval of launches with itinerary $w$ lies in it; by Lemma~\ref{lem:unfold} the itineraries of the unfolded orbit and of
$T_G$ determine each other, so the section is the cell of $T_G$ with that itinerary. Two non-parallel lines $s = A_1e + C_1$, $s =
A_2e + C_2$ meet at $e = (C_2 - C_1)/(A_1 - A_2)$.
\end{proof}

The polygons $P_w$ are the \emph{cells of the atlas}, and a cell of $T_G$ at $G$ is the section of one of them by $e = 2G$. The
slopes of their sides are ordered in time.

\begin{lemma}[Levels and cut slopes]\label{lem:slope}
Let $G \in (0, 1)$ and follow a leg itinerary up to closure at step $\ell$. Then $\mu_\nu \ge 0$ for $0 \le \nu \le \ell$. With $U_\nu :=
\mu_1 + \dots + \mu_\nu$ and $N_\nu := n_0 + \dots + n_{\nu - 1}$, $y_\nu = s/2 - 2GU_\nu - 2N_\nu$; the cut $y_\nu = 0$ at step $\nu$
is the line $s = 2U_\nu e + 4N_\nu$, and the cut $y_\nu - \mu_{\nu+1}G = m + \frac12$, $m \in \Z$, is the line $s = (U_\nu +
U_{\nu+1})e + 4N_\nu + 2m + 1$. Give the first the time $\nu$ and the second the time $\nu + \frac12$. Then the slope of the cut at time
$\tau$ is non-decreasing in $\tau$, with increments $\mu_{\nu+1}$ from $\nu$ to $\nu + \frac12$ and from $\nu + \frac12$ to $\nu + 1$.
\end{lemma}

\begin{proof}
$\mu_{\nu+1} = \mu_\nu + \sgn y_\nu$, $\mu_0 = 0$ and $y_0 = s/2 > 0$, so $\mu_1 = 1$. Suppose some $\mu_\nu < 0$, with $\nu$ least.
Then $\mu_{\nu-1} = 0$ and $y_{\nu-1} < 0$, and $\nu - 1 \ge 2$, $\mu_{\nu-2} = 1$, $y_{\nu-2} < 0$. By Lemma~\ref{lem:unfold},
$k_{1,\nu-1} = 0$, so the step into $\nu - 1$ reflected $p_{\nu-2}$ in a point $u = k_{2,\nu-1} \in 2\Z$ with $|u - p_{\nu-2}| < 1$,
and $u \ne 0$ as the orbit has not closed; so $|u| \ge 2$, and $p_{\nu-2}$ and $p_{\nu-1} = 2u - p_{\nu-2}$ have the sign of $u$.
As $y_\nu = (-1)^\nu p_\nu/2$, $\sgn y_{\nu-1} = -\sgn y_{\nu-2} = +1$, a contradiction. The formula for $y_\nu$ is the sum of $y_{\nu+1} =
y_\nu - 2\mu_{\nu+1}G - 2n_\nu$; substituting $G = e/2$ and solving for $s$ gives the lines. Their slopes are $2U_\nu$ at time $\nu$, $2U_\nu
+ \mu_{\nu+1}$ at time $\nu + \frac12$ and $2U_\nu + 2\mu_{\nu+1}$ at time $\nu + 1$.
\end{proof}

So the level is the absolute value of $k_1$, and every cut of a leg cell has slope $\ge 0$; the box edges $s = 0$ (the cut $y_0 =
0$, time $0$) and $s = 1$ have slope $0$, and every other cut has time $\ge \frac12$ and slope $\ge 1$. Equal slopes at different
times occur only across a step with $\mu_{\nu+1} = 0$; such lines are parallel. Lemmas~\ref{lem:atlas} and~\ref{lem:slope} are
Proposition~0(ii) and (iii).

At a rational $G$ the map $T_G$ permutes the cells of a lattice, and reversibility pairs the leg cells that close. Let $S(\mu, y) :=
(-\mu, -y)$. Off the cut set $S$ commutes with $T_G$, and $S\iota S = \iota$, so $S$ maps the fold to itself.

\begin{lemma}[Parity of the leg]\label{lem:tgparity}
Let $G = r/q \in (0, 1)$ in lowest terms, and put $\varpi := 1/q$ if $q$ is even and $\varpi := 1/(2q)$ if $q$ is odd.
The leg $\{0\} \times (0, \frac12)$ of $T_G$ is cut by $\varpi\Z$ into $1/(2\varpi)$ intervals, the \emph{lattice intervals}, each of which reaches the fold as a whole or not at
all, and the number of those that never reach it is $\equiv 1/(2\varpi) \pmod 2$. In particular, if $q$ is odd, or $q \equiv 2 \pmod 4$, an
interval of launches of length $2\varpi$ never reaches the fold, and $G$ is not a finite point.
\end{lemma}

\begin{proof}
\emph{Cells.} The cuts of $T_G$ are $y = 0$ and $y - \mu'G \in \frac12 + \Z$, i.e.\ $y \in (\mu'r + q/2)/q + \Z$; they lie in
$\varpi\Z$ (at even $q$, $q/2$ is an integer). Its translations $2(\mu'G + n)$ lie in $\frac2q\Z \subset 2\varpi\Z$. So $T_G$ maps each
open cell $\{\mu\} \times (i\varpi, (i+1)\varpi)$ onto another by a translation, and the fold, $\mu' = 0$ and $\mu'G + n = 0$, is a union of
cells. Hence each lattice interval $I_i := \{0\} \times (i\varpi, (i+1)\varpi)$, $0 \le i < 1/(2\varpi)$, reaches the fold as a whole, at one step, or not at
all.

\emph{The pairing.} Let $I_i$ reach the fold first at step $\ell - 1$, let $X_0$ be the midpoint of $I_i$, and $X_k = (\mu_k,
y_k) := T_G^k X_0$. By Lemma~\ref{lem:rev} the orbit has minimal period $2\ell$, $\iota X_k = X_{-k-1}$, and $X_k$ is on the
fold if and only if $\ell \mid k + 1$. Each step changes $\mu$ by $\pm1$, and the fold step gives $\mu_\ell = 0$, so $\ell$ is
even. Further, $T_G\iota X_k = X_k$ if and only if $X_{-k} = X_k$, if and only if $\ell \mid k$; so $X_\ell \in
\operatorname{Fix}(T_G\iota) = \{0\} \times [-\frac12, \frac12)$, in an open cell, and one of $X_\ell$, $SX_\ell$ lies in a
lattice interval $I_{i^*}$. Its orbit, $X_{\ell + k}$ or $SX_{\ell + k}$, first reaches the fold at $k = \ell - 1$ and is back at
$X_{2\ell} = X_0$, resp.\ $SX_0$, at $k = \ell$; so $(i^*)^* = i$.

\emph{No fixed point.} Suppose $i^* = i$. On $I_i$, $T_G^\ell$ is a translation, so if $X_\ell \in I_i$ it maps $I_i$ onto
itself and $X_\ell = X_0$, against the minimal period; and if $SX_\ell \in I_i$, then $ST_G^\ell$ maps $I_i$ onto itself
reversing orientation, so it fixes the midpoint: $X_\ell = SX_0$. Then $X_{\ell + k} = SX_k$ for all $k$, and with $\iota X_k =
X_{-k-1}$ this gives $S\iota X_k = X_{\ell - k - 1}$. At $k = \frac\ell2 - 1$ it reads $S\iota X_k = T_G X_k$, i.e.\ $(\mu_k
+ \sgn y_k, -y_k) = (\mu_k + \sgn y_k, y_k - 2c)$ with $c \in \mu_{k+1}G + \Z \subset \frac1q\Z \subset \varpi\Z$. So $y_k = c$, an end of a
cell, while $X_k$ lies in an open cell. Hence $i \mapsto i^*$ is an involution without fixed points on the lattice intervals that reach the fold, there
is an even number of them, and the number of the others is $\equiv 1/(2\varpi) \pmod 2$. If $1/(2\varpi)$ is odd some lattice interval, an interval of
launches $s$ of length $2\varpi$, never closes.
\end{proof}

\begin{corollary}\label{cor:fourq}
Every rational finite point of $T_G$ has denominator divisible by $4$.
\end{corollary}

Rationality comes from the atlas. Let $G^*$ be a finite point, $e^* := 2G^*$, with cells $C_1 < \dots < C_N$, the sections of atlas
cells $P_1, \dots, P_N$, and junctions $0 = s_0 < s_1 < \dots < s_N = 1$. Call $s_j$ a \emph{$\sigma$-defect}, $\sigma = \pm 1$, if
just to the side $\sigma$ of $e^*$ the section of $P_j$ ends strictly below the start of the section of $P_{j+1}$ (for $s_0$: the
section of $P_1$ starts above $s = 0$; for $s_N$: the section of $P_N$ ends below $s = 1$).

\begin{lemma}[Two-sided defect]\label{lem:defect}
For each $\sigma$ some junction is a $\sigma$-defect, and at every $\sigma$-defect at least two distinct lines \textup{(}of constraints, or box lines\textup{)} pass
through $(e^*, s_j)$.
\end{lemma}

\begin{proof}
Fix $\sigma$ and suppose no junction is a $\sigma$-defect. Take a junction $s_j$, $0 < j < N$, and $v := (e^*, s_j)$. There is a ball
$\Omega \ni v$ on which every constraint of $P_j$ and of $P_{j+1}$ not tight at $v$ is strict. Each constraint of $P_j$ tight at $v$ is an
upper bound $s < L(e)$ (a lower bound tight at $v$ would empty the section of $P_j$ just below $s_j$), so $P_j \cap \Omega = \{s < \min_{L
\in \mathcal L_j} L(e)\} \cap \Omega$, and likewise $P_{j+1} \cap \Omega = \{s > \max_{L \in \mathcal L'_j} L(e)\} \cap \Omega$, every line through
$v$. On the side $\sigma$ the minimum and the maximum are each attained by the line of extreme slope; the disjointness of $P_j$ and
$P_{j+1}$ forbids the minimum to lie above the maximum, and the absence of a $\sigma$-defect forbids it below, so they are attained by
lines through $v$ with the same slope, i.e.\ by the same line $L^*$. Hence $\Omega \cap \{\sigma(e - e^*) > 0\} \subset P_j \cup P_{j+1}
\cup L^*$. The same holds at $s_0$ with the box line $s = 0$ in place of $\mathcal L_0$, and at $s_N$ with $s = 1$. Every other point
of the segment $\{e^*\} \times [0, 1]$ lies in some open $P_i$. By compactness there is $\eta > 0$ such that every point of $(e^*, e^*
+ \sigma\eta) \times [0, 1]$ lies in some $P_i$ or on one of finitely many lines. So for every $e$ strictly between $e^*$ and $e^* +
\sigma\eta$ the sections of $P_1, \dots, P_N$, cells of $T_{e/2}$ by Lemma~\ref{lem:atlas}, cover $(0, 1)$ up to finitely many
points, and $e/2$ is a finite point. That interval contains a $G$ with odd denominator, against Lemma~\ref{lem:tgparity}. Finally,
if only one line passed through a $\sigma$-defect $v$, then $\mathcal L_j = \mathcal L'_j = \{L^*\}$ (or the box line), and the
argument above shows that no gap opens on either side.
\end{proof}

\begin{theorem}\label{thm:rational}
Every finite point of $T_G$ is a rational $r/q$ with $4 \mid q$.
\end{theorem}

\begin{proof}
By Lemma~\ref{lem:defect} the line $e = e^*$ carries a meeting point of two distinct such lines, so $e^*$ is rational by
Lemma~\ref{lem:atlas}, and $4 \mid q$ by Corollary~\ref{cor:fourq}.
\end{proof}

\begin{proposition}\label{prop:above}
No $G \in (\frac12, 1)$ is a finite point of $T_G$.
\end{proposition}
The proof, below, is the parity of Lemma~\ref{lem:tgparity} with a walk over a rotation. With it and $q \ne 2$,
every finite point lies in $(0, \frac12)$. This is the arithmetic half of Theorem~1. Note what it does not use: nothing about rooms, scales,
renormalization or the range of the steps, only the integer lines and the parity lemma.


\subsection*{A walk over a rotation}
Above $\frac12$ the first pair of levels is a rotation carrying a nearest-neighbour walk (the sequel \cite{TGIB} meets
another). Let $R(Y) := Y + \beta$ on $\R/2\Z$, $\beta$
rational, with period $M$, so every orbit is a coset of $\varkappa\Z$, $\varkappa := 2/M$. Let $d : \R/2\Z \to \{-1, 0, 1\}$ be
constant on each of finitely many half-open intervals. For $Y_0$ put $Y_j := R^jY_0$, $V_0 := 0$, $V_{j+1} := V_j +
d(Y_j)$, and $\Sigma(Y_0) := V_M$; call $Y_0$ a \emph{start} if $d(R^{-1}Y_0) = 1$.

\begin{lemma}\label{lem:walk}
\begin{enumerate}
\item If $\Sigma(Y_0) = 0$ and $Y_0$ is a start, then $V_{M-1} = -1$.
\item If $\Sigma = 1$ on an open set, there is an open interval of starts $Y$ with $V_j(Y) \ge 0$ for all $j \ge 0$.
\item Let $d = \epsilon$ on $[a, m)$, $-\epsilon$ on $[m, b)$ and $0$ elsewhere, with $m - a = b - m$ and $\epsilon = \pm1$. If $a,
m, b$ lie in one coset of $\varkappa\Z$, then $\Sigma \equiv 0$. If $a, b$ lie in one coset of $\varkappa\Z$ and $m$ in the coset
shifted by $\frac\varkappa2$, then $\Sigma(Y_0) \in \{1, -1\}$, and each value is taken on an open set.
\end{enumerate}
\end{lemma}

\begin{proof}
(i) $V_M = 0$ and $d(Y_{M-1}) = d(R^{-1}Y_0) = 1$. (ii) Take $Y_0$ in the open set, with orbit off the ends of the intervals.
Since $V_{j+M} = V_j + 1$, $h := \min_j V_j$ exists; let $j_0$ be the last index with $V_{j_0} = h$. Then $d(Y_{j_0}) = 1$, so
$Y_* := Y_{j_0+1}$ is a start, and $V_j(Y_*) = V_{j_0+1+j}(Y_0) - h - 1 \ge 0$ for all $j \ge 0$. Every $Y$ closer to $Y_*$ than
the orbit of $Y_*$ is to the ends has the same values $d(R^jY)$, $-1 \le j < M$, hence the same walk. (iii) An interval
$[\alpha, \beta')$ with both ends in one coset of $\varkappa\Z$ contains exactly $(\beta' - \alpha)/\varkappa$ points of every coset.
In the second case $m - a = (L + \frac12)\varkappa$ with $L \in \Z$, and the orbit $c + \varkappa\Z$ has $L + 1$ points in $[a, m)$
and $L$ in $[m, b)$ if $(c - a)/\varkappa \bmod 1 \in [0, \frac12)$, and the reverse otherwise.
\end{proof}

\subsection*{\texorpdfstring{Above $\frac12$}{Above 1/2}}
We work in the unfolded orbit (Definition~\ref{def:calc}); Figure~\ref{fig:above} shows the walk below at one $G$.
Let $\frac12 < G < 1$, $e = 2G \in (1, 2)$, $\beta := 4 - 2e \in (0, 2)$, and $\Delta_0 := [e - 1, 3e - 3)$, $\Delta_1 := [3e - 3, 2e -
1)$, $\Delta_2 := [2e - 1, e + 1)$, intervals of lengths $2e - 2$, $2 - e$, $2 - e$.

\begin{lemma}\label{lem:above}
Let $e - 1 < s < 1$ be off the cut points, and write $p_{2j} = 2n_j + X_j$ with $X_j \in [e - 1, e + 1)$. Then $n_0 = 0$ and,
as long as $n_j \ge 0$, hit $2j + 1$ does not leave the first pair, $X_{j+1} \equiv X_j + \beta \pmod 2$, and $n_{j+1} - n_j =
0, +1, -1$ for $X_j \in \Delta_0, \Delta_1, \Delta_2$; at the first $j$ with $n_j = 0$ and $X_j \in \Delta_2$ the trajectory closes, at hit $2j + 2$.
\end{lemma}

\begin{proof}
Let $p_{2j} = z = 2n + X$ with $n \ge 0$, $k_1 = 0$ and $k_2$ even, as at the launch, where $z = s$, $n = 0$, $X = s$. Then $z
\ge X > 0$, and hit $2j + 1$ has $g = 1$, $k_1' = 1$ and $k_2'$ the even integer with $-z + e + k_2' \in (-1, 1)$, i.e.\ $k_2' =
2n$ as $X - e \in [-1, 1)$; so $p_{2j+1} = 2n + 2e - X \ge 2e - X > e - 1 > 0$. Hit $2j + 2$ has $g = 1$, $k_1'' = 0$ and $k_2''$
the even integer nearest to $p_{2j+1}$; as $2e - X \in (e - 1, e + 1] \subset (0, 3)$, $k_2'' = 2n + 2\cdot\mathbf 1[X < 2e -
1]$. The trajectory closes if and only if $k_2'' = 0$, i.e.\ $n = 0$ and $X \in \Delta_2$. Otherwise $p_{2j+2} = 2k_2'' - p_{2j+1} =
z + \beta - 4\cdot\mathbf 1[X \ge 2e - 1]$. On $\Delta_0$ this is $2n + (X + \beta)$ with $X + \beta \in [3 - e, e + 1)$; on $\Delta_1$
it is $2(n + 1) + (X + \beta - 2)$ with $X + \beta - 2 \in [e - 1, 1)$; on $\Delta_2$ it is $2(n - 1) + (X + \beta - 2)$ with $X +
\beta - 2 \in [1, 3 - e)$.
\end{proof}

\begin{figure}[htbp]
\centering
\includegraphics[width=\textwidth]{fig_above.pdf}
\caption{The walk of Lemma~\ref{lem:above} at $G = \frac9{16}$: $e = \frac98$, $\beta = 4 - 2e = \frac74$. Left: the circle $\R/2\Z$,
read as $[e - 1, e + 1)$ clockwise from the top, cut into $\Delta_0 = [\frac18, \frac38)$, $\Delta_1 = [\frac38, \frac54)$, $\Delta_2 = [\frac54,
\frac{17}8)$, on which $n$ changes by $0$, $+1$, $-1$. The ticks bound the launches $(e - 1, 1)$; the dots are the eight points
$X_j$ of the orbit of $s = \frac9{10}$. Right: $n_j$ against $j$ for four launches. A launch closes, at hit $2j + 2$, at the first
$j$ with $n_j = 0$ and $X_j \in \Delta_2$ (crosses). The launches in $(\frac18, \frac38)$, $(\frac38, \frac58)$, $(\frac58, \frac78)$
close at hits $4$, $8$, $12$; those in $(\frac78, 1)$ gain $1$ in every period of $8$ steps and never close, so $\frac9{16}$ is
not a finite point. The interval $(\frac78, 1)$ has length $2/q = \frac18$ (Corollary~\ref{cor:twoq}).}
\label{fig:above}
\end{figure}

\begin{proof}[Proof of Proposition~\ref{prop:above}]
By Theorem~\ref{thm:rational} it suffices to treat $G = r/q$ rational, in lowest terms. If $q$ is odd, Lemma~\ref{lem:tgparity} applies. Let $q$ be even, so $r$ is odd. By
Lemma~\ref{lem:above} the launches $s \in (e - 1, 1)$ carry the walk of Lemma~\ref{lem:walk} with $V = n$, $d = 0, 1, -1$ on
$\Delta_0, \Delta_1, \Delta_2$ and rotation $\beta$; they close at the first $j$ with $V_{j+1} = -1$, and never close if the walk stays $\ge
0$. They are starts, since $(e - 1, 1)$ is the image of $\Delta_1$ under the rotation up to its end points. As $\beta/2 = (q - r)/(q/2)$
in lowest terms, $\varkappa = 4/q$, and $|\Delta_1| = |\Delta_2| = 2 - e = \frac{q - r}2\varkappa$ with $q - r$ odd: the outer ends of $\Delta_1 \cup
\Delta_2$ lie in one coset of $\varkappa\Z$ and the common end in the other half-coset. By Lemma~\ref{lem:walk}(iii) and (ii) an open
interval of launches never closes, so $G$ is not a finite point.
\end{proof}

The same walk measures what is left open.

\begin{corollary}\label{cor:twoq}
Let $G = r/q \in (\frac12, 1)$ in lowest terms, with $q$ even. The launches $s \in (e - 1, 1)$ that never close form one open
interval, of length exactly $2/q$.
\end{corollary}

\begin{proof}
As in the proof of Proposition~\ref{prop:above}, the walk of a launch $s$ is that of Lemma~\ref{lem:walk} with $Y_0 = X_0 = s$,
rotation $\beta = 4 - 2e$ of period $M = q/2$, $\varkappa = 4/q$, and $d = \epsilon = 1$ on $[a, m) = \Delta_1$, $d = -1$ on $[m, b) =
\Delta_2$, $d = 0$ on $\Delta_0$, where $a = 3e - 3$, $m = 2e - 1$, $b = e + 1$; the points $e - 1 \equiv b \pmod 2$ and $a$ lie in one coset
$\Gamma_a$ of $\varkappa\Z$ (as $a - (e - 1) = (r - \frac q2)\varkappa$), and $m$ in the coset $\Gamma_m = \Gamma_a + \frac\varkappa2$.
\emph{Cut points.} In the proof of Lemma~\ref{lem:above} the integers $k_2'$, $k_2''$ change only where $X_j \equiv e - 1$ or $X_j
= 2e - 1$, so a launch whose orbit $X_0, X_1, \dots$ avoids $\Gamma_a \cup \Gamma_m$ is off the cut points along the first pair,
and by that lemma it never closes if and only if $V_j \ge 0$ for all $j \ge 0$. The launches are the starts: the starts are the
points of $R(\Delta_1) = [e - 1, 1)$.
\emph{The sum.} By the proof of Lemma~\ref{lem:walk}(iii), on an orbit $c + \varkappa\Z$ off $\Gamma_a \cup \Gamma_m$, $\Sigma = 1$
if $(c - a)/\varkappa \bmod 1 \in (0, \frac12)$ and $\Sigma = -1$ otherwise. If $\Sigma = -1$ then $V_{j+M} = V_j - 1$ and every
start of the orbit closes.
\emph{One start per orbit.} Let $\Sigma = 1$, take a point $Y_0$ of the orbit and extend its walk to all $j \in \Z$ by $V_{j+1} =
V_j + d(Y_j)$, so $V_{j+M} = V_j + 1$. The point $Y_k$ is a start with $V_j(Y_k) = V_{k+j} - V_k \ge 0$ for all $j \ge 0$ if and
only if $V_{k-1} = V_k - 1$ and $V_i \ge V_k$ for all $i \ge k$, i.e.\ if and only if $k - 1$ is the last index at which the walk
takes the value $V_k - 1$. The steps are $0, \pm1$ and $V_j \to \pm\infty$ as $j \to \pm\infty$, so every value $h$ is taken and
has a last index; hence there is exactly one such $k$ for each $h$, and, as $V_{k + M} = V_k + 1$, exactly one in each period:
the orbit has exactly one launch that never closes.
\emph{One interval.} The orbits with $\Sigma = 1$ are those of $c \in J := (c_a, c_a + \frac\varkappa2)$, $c_a \in \Gamma_a$, an
open interval between consecutive points of $\Gamma_a$ and $\Gamma_m$. As $c$ runs through $J$ no point of its orbit crosses
$\Gamma_a \cup \Gamma_m$, which contains every end of $\Delta_0$, $\Delta_1$, $\Delta_2$ and of $[e - 1, 1)$; so the walk of each orbit point, and
with it the index of the launch that never closes, is constant, and that launch moves by translation with $c$. The launches that
never close are therefore one open interval, of length $|J| = \varkappa/2 = 2/q$.
\end{proof}

\section{The geometry at a finite point}\label{sec:finitegeom}

Keep the notation of Lemma~\ref{lem:defect}: $G^*$ a finite point, $e^* = 2G^*$, cells $C_1 < \dots < C_N$ the sections of $P_1,
\dots, P_N$, junctions $s_j$ and $v_j := (e^*, s_j)$. Let $\mathrm{Lo}_j$ be the set of lines of the upper constraints of $P_j$ tight at
$v_j$ (for $j = 0$, the box line $s = 0$) and $\mathrm{Up}_j$ that of the lower constraints of $P_{j+1}$ tight at $v_j$ (for $j = N$, the
line $s = 1$). The \emph{kink} $\kappa_i \ge 0$ of $C_i$ is the spread, maximum minus minimum, of the slopes of the lines of $P_i$'s
lower constraints tight at its lower end; put $\kappa_0 = \kappa_{N+1} := 0$.

\begin{theorem}[Gap alternation]\label{thm:alt}
\begin{enumerate}
\item At every junction the minimal slope in $\mathrm{Lo}_j$ equals the minimal slope in $\mathrm{Up}_j$; both are attained by one
line $L_j$, the first cut met by the orbit of the launch $s_j$ \textup{(}the box line if $j = 0, N$\textup{)}, and every other line of
$\mathrm{Lo}_j \cup \mathrm{Up}_j$ is strictly steeper.
\item The spread of the slopes at the upper end of $C_i$ is also $\kappa_i$. Just to the right of $e^*$ the cells $C_j$ and $C_{j+1}$
pull apart at rate $\kappa_{j+1}$, and just to the left at rate $\kappa_j$: the section of $P_{j+1}$ starts $\kappa_{j+1}(e - e^*)$
above the end of that of $P_j$ for small $e - e^* > 0$, and $\kappa_j(e^* - e)$ above it for small $e^* - e > 0$.
\item Hence the junctions at which a gap opens on the side $+$ are exactly the lower ends of the kinked cells, and those at which a
gap opens on the side $-$ are exactly their upper ends. Read from $s = 0$ to $s = 1$, each junction's sides in the order $(-, +)$,
the signs of the gaps alternate $+, -, +, -, \dots$, starting with $+$ and ending with $-$, one pair $(+, -)$ for each kinked cell; a
junction opens on both sides exactly when it is the common end of two adjacent kinked cells.
\end{enumerate}
\end{theorem}

\begin{proof}
(i) Let $0 < j < N$. The launch $s_j$ lies in no cell. If its orbit met no cut up to the closure of the itinerary of $C_j$,
launches near $s_j$ would share that itinerary and $C_j$ would not be maximal; so let $\tau$ be the earliest time (in the sense of
Lemma~\ref{lem:slope}) at which the orbit of $s_j$ lies on a cut. Before $\tau$ it is strictly off every cut, so the launches near
$v_j$ share its itinerary up to $\tau$; in particular $C_j$ and $C_{j+1}$ do, and neither closes before $\tau$. The cut at $\tau$ has
$s$-coefficient $\pm\frac12$, so along $e = e^*$ it changes sign at $s_j$: the two cells lie on opposite sides of its line $L_j$, which is
therefore an upper constraint of $P_j$ and a lower constraint of $P_{j+1}$, tight at $v_j$. Any other constraint of $P_j$ (or
$P_{j+1}$) tight at $v_j$ is a cut met by the orbit of $s_j$ continued along the itinerary of $C_j$ (or $C_{j+1}$), at a time $\ge
\tau$; the two itineraries agree up to $\tau$, so by Lemma~\ref{lem:slope} along each its slope is at least that of $L_j$, and two
distinct lines through $v_j$ have distinct slopes. At $j = 0$ the tight lower lines of $P_1$ are the box $s > 0$, of slope $0$, and
cuts of time $\ge \frac12$, of slope $\ge 1$; at $j = N$ the tight upper lines of $P_N$ are the box $s < 1$ and cuts of time $\ge
\frac12$.

(ii) Near $v_j$, as in the proof of Lemma~\ref{lem:defect}, $P_j = \{s < \min_{\mathrm{Lo}_j} L(e)\}$ and $P_{j+1} = \{s >
\max_{\mathrm{Up}_j} L(e)\}$. At $e = e^* + t$ the top of the section of $P_j$ is $s_j + t\min A(\mathrm{Lo}_j)$ for $t > 0$ and $s_j +
t\max A(\mathrm{Lo}_j)$ for $t < 0$, where $A(\cdot)$ denotes the slopes, and the bottom of that of $P_{j+1}$ is $s_j + t\max
A(\mathrm{Up}_j)$ for $t > 0$ and $s_j + t\min A(\mathrm{Up}_j)$ for $t < 0$. So the gap grows at rate $\max A(\mathrm{Up}_j) - \min
A(\mathrm{Lo}_j)$ on the right and $\max A(\mathrm{Lo}_j) - \min A(\mathrm{Up}_j)$ on the left; by (i) both minima are the slope of $L_j$,
so the rates are the spreads of $\mathrm{Up}_j$ and of $\mathrm{Lo}_j$. The spread of $\mathrm{Up}_j$ is $\kappa_{j+1}$ by definition. For
$\mathrm{Lo}_j$: by Lemma~\ref{lem:atlas} $p_{\ell-1} = \hat c(e) - s$ along the itinerary of $C_j$, with $\hat c$ affine in $e$, and by
Corollary~\ref{cor:reversal} at each $e$ the map $s \mapsto \hat c(e) - s$ is the reversal of the section of $P_j$ and exchanges the
lines of its constraints, the box lines included; so $(e, s) \mapsto (e, \hat c(e) - s)$ is an affine involution of $P_j$ that maps its lower end on $e = e^*$ to its upper end
and the lines tight there to the lines tight there, slopes $A \mapsto \hat c' - A$. The extreme slopes, hence the spreads, correspond. The
box lines are single lines, of spread $0$.

(iii) By (ii), $s_j$ opens on the side $+$ if and only if $\kappa_{j+1} > 0$, and on the side $-$ if and only if $\kappa_j > 0$.
\end{proof}

\begin{corollary}\label{cor:geom}
Let $G^* = r/q$ be a finite point.
\begin{enumerate}
\item \textup{(Drift.)} For every $G \in (0, 1)$ each end of each leg cell, along its atlas cell, is a non-decreasing function of $G$,
strictly increasing wherever no box edge is tight: as $G$ grows the cells move up the leg.
\item \textup{(Rates.)} Every kink lies in $(q/2)\Z_{\ge 0}$, so every gap opens at a positive multiple of $q/2$ \textup{(}per unit of
$e$\textup{)}. A kink is an odd multiple of $q/2$ exactly when its two extreme lines are of different types, one sign constraint and
one rounding constraint.
\item \textup{(The uncovered measure.)} Let $A_*$ be the largest slope $A$ of a constraint line $s = Ae + C$ of the cells of $G^*$
\textup{(}Lemma~\ref{lem:atlas}; $A_* \ge 1$, as the rounding constraint of hit $1$ has slope $1$\textup{)}, and $\eta := 1/(qA_*)$. For $0 < |G - G^*| < \eta$ the launches outside the sections of
$P_1, \dots, P_N$ are exactly the gaps of \textup{(}ii\textup{)} of Theorem~\ref{thm:alt}, of total length $2|G - G^*|\sum_i
\kappa_i$, the same on both sides.
\item \textup{(Kinked cells are long.)} A cell with kink $\kappa$ whose levels are at most $\mu_{\max}$ has closing hit $\ell \ge
\kappa/(2\mu_{\max})$; in particular $\ell \ge q/(4\mu_{\max})$ if it is kinked.
\end{enumerate}
\end{corollary}

\begin{proof}
(i) By Lemma~\ref{lem:slope} every cut of a leg cell has slope $\ge 0$, and $\ge 1$ except the box edges. (ii) Two lines $s = A_ie +
C_i$ through one point of $e = e^* = 2r/q$ have $(A_1 - A_2)\,2r/q = C_2 - C_1 \in \Z$, and $r$ is odd as $q$ is even
(Theorem~\ref{thm:rational}), so $A_1 - A_2 \in (q/2)\Z$, and $(A_1 - A_2)r/(q/2) = C_2 - C_1$, which is odd for a sign and a rounding
line and even for two lines of one type (Lemma~\ref{lem:atlas}). (iii) By Lemma~\ref{lem:atlas} every constraint line is $s = Ae + C$ with $A, C \in \Z$; at $e^* = 2r/q$, $q$ even, it takes a value in
$(2/q)\Z$, and so do the cell ends, which are values of tight lines. Let $[\mathrm{lo}, \mathrm{hi}]$ be the closure of a cell
$C_i$. A lower constraint line of $P_i$ not tight at $\mathrm{lo}$ is $< \mathrm{lo}$ at $e^*$, hence $\le \mathrm{lo} - 2/q$; an upper one
not tight at $\mathrm{hi}$ is $\ge \mathrm{hi} + 2/q$; and $\mathrm{hi} - \mathrm{lo} \ge 2/q$. Every line has slope in $[0, A_*]$
(Lemma~\ref{lem:slope}; the box lines have slope $0$), so two lines move apart by at most $A_*|e - e^*| < 2/q$ when $|G - G^*| < \eta$.
Hence for such $G$ the section of $P_i$ is the nonempty interval between the highest line tight at $\mathrm{lo}$ and the lowest line
tight at $\mathrm{hi}$: the non-tight constraints stay strict on it. At each junction $s_j$ the complement of $P_j \cup P_{j+1}$ (for $j = 0, N$ read $P_0$,
$P_{N+1}$ as empty, the wedge then bounded by the box line) is therefore the wedge between $\min_{\mathrm{Lo}_j}$ and $\max_{\mathrm{Up}_j}$, of length $|e - e^*|$ times the rate of
Theorem~\ref{thm:alt}(ii), and the rates on each side sum to $\sum_i \kappa_i$. Since $A_* \le 2\max_i U^{(i)}_{\ell_i}$, the largest
$U_\ell$ of Lemma~\ref{lem:slope} along a cell, $\eta$ is read off the cells.
(iv) If the lower end of $C_i$ is tight at cuts of times $\tau_1 < \dots < \tau_r$, then $\kappa_i$ is the difference of their
slopes, which by Lemma~\ref{lem:slope} grows by $2\mu_{\nu+1} \le 2\mu_{\max}$ per step, over at most $\ell$ steps; and $\kappa \ge q/2$
if $\kappa > 0$, by (ii).
\end{proof}

\begin{remark}\label{rem:eta}
On the $154$ finite points with $q \le 128$ (Section~\ref{sec:census}) the bound $\eta = 1/(qA_*)$ is within a factor $16$ of the
truth: the identity of (iii) holds at $|G - G^*| = \eta$ at all of them (computed exactly), and, doubling the distance, first fails
(on one side or the other) at $2\eta$ at $98$ of them, at $4\eta$ at $44$, at $8\eta$ at $8$ and at $16\eta$ at $4$.
\end{remark}

\begin{theorem}[The total kink]\label{thm:kodd}
At every finite point $G^* = r/q$, $\sum_i \kappa_i = (q/2)\chi$ with $\chi$ odd; in particular some cell is kinked. Moreover,
at every Farey neighbour $G' = r'/q'$ of $G^*$ \textup{(}$|r'q - rq'| = 1$\textup{)} with $q' > A_*$ \textup{(}Corollary~\ref{cor:geom}(iii)\textup{)}, the gaps consist of exactly
$\chi$ intervals of the lattice of Lemma~\ref{lem:tgparity} at $G'$.
\end{theorem}

\begin{proof}
$\chi \in \Z$ by Corollary~\ref{cor:geom}(ii). Take a Farey neighbour $G' = r'/q'$ with $q' > A_*$; then $0 < |G' - G^*| = 1/(qq') < \eta$,
$\eta$ as in Corollary~\ref{cor:geom}(iii), and such neighbours exist on both sides of $G^*$. As $q$ is even and $r'q - rq' = \pm1$, $q'$ is odd. By
Lemma~\ref{lem:tgparity} at $G'$ the leg is cut into $q'$ lattice intervals of length $1/q'$ in $s$, and every cut point of $T_{G'}$ is a
lattice point. Each section $P_i \cap \{e = 2G'\}$ is a closing cell of $T_{G'}$ (Lemma~\ref{lem:atlas}), so a union of lattice
intervals; the pairing $i \mapsto i^*$ of the proof of Lemma~\ref{lem:tgparity} sends the lattice interval of $s$ to the one containing
$p_{\ell-1}(s)$ ($X_\ell = \iota X_{\ell-1}$ and $\iota$ keeps $y$), which is the reversal of the cell, and it has no fixed point. So each
section holds an even number of lattice intervals. The complement is the gaps, of total length $2|G' - G^*|(q/2)\chi = \chi
|r'q - rq'|/q' = \chi/q'$: exactly $\chi$ lattice intervals. So $q'$ is an even number plus $\chi$, and
$\chi$ is odd.
\end{proof}

\begin{proof}[Proof of Theorem~1]
Rationality and $4 \mid q$ are Theorem~\ref{thm:rational}; $G^* \ne \frac12$ as $4 \nmid 2$, and $G^* \notin (\frac12, 1)$ by
Proposition~\ref{prop:above}. By Theorem~\ref{thm:kodd} some cell is kinked. By Corollary~\ref{cor:geom}(iii) the leg opens only at
the junctions, and by Theorem~\ref{thm:alt}(iii) exactly at the ends of the kinked cells,
toward larger $G$ at the lower and toward smaller $G$ at the upper end, alternating; a kinked cell opens on both sides.
Theorem~\ref{thm:kodd} gives the total kink and the Farey neighbours.
\end{proof}

By Corollary~\ref{cor:geom}(ii), $\chi$ is congruent modulo $2$ to the number of kinked cells whose extreme lines are of mixed
type, so at least one kinked cell has a sign and a rounding constraint as its extreme pair (for the values of $\chi$ and the
numbers of kinked cells that occur, see Section~\ref{sec:census}). By \cite{TGIB} every point of its continued-fraction
class has $\chi = 1$ with a single kinked cell.

\begin{remark}[The example $G^* = \frac7{40}$]\label{rem:cert}
At $e^* = \frac7{20}$ the cell with closing hit $\ell = 2$ has the step word $g = (1, 1)$, $\delta = (0, 0)$, and the cells with
$\ell = 18, 22, 26$ have
\begin{gather*} g = (1, \underbrace{-1, \dots, -1}_{\ell - 2}, 1), \\ \delta = (0, 0, -1, -2, \dots, -h, -h, \dots, -2, -1, 0, 0),
\qquad h = \tfrac\ell2 - 2, \end{gather*}
so their levels are $1, 2, 1, 2, \dots, 1$ up to the fold. Along each word every constraint of Proposition~0(iii) is an affine
function of $s$, so it holds on the open cell as soon as it holds at the two ends, and there it is strict except for the lines
in the table: the dashed lines of Figure~\ref{fig:fp}, written $s = Ae + C$ with the step $\nu$ at which they are met.
\begin{center}\footnotesize
\begin{tabular}{lll}
cell, $\ell$ & end & tight constraints \\ \hline
$(0, \frac7{10})$, $2$ & lower & the box line $s = 0$ \\
 & upper & sign, $\nu = 1$: $s = 2e$ \\[2pt]
$(\frac7{10}, \frac45)$, $18$ & lower & sign, $\nu = 1$: $s = 2e$; rounding, $\nu = 7$: $s = 22e - 7$ \\
 & upper & rounding, $\nu = 9$: $s = 28e - 9$; sign, $\nu = 16$: $s = 48e - 16$ \\[2pt]
$(\frac45, \frac9{10})$, $22$ & lower & rounding, $\nu = 9$: $s = 28e - 9$ \\
 & upper & rounding, $\nu = 11$: $s = 34e - 11$ \\[2pt]
$(\frac9{10}, 1)$, $26$ & lower & rounding, $\nu = 11$: $s = 34e - 11$; rounding, $\nu = 25$: $s = 74e - 25$ \\
 & upper & the box line $s = 1$; rounding, $\nu = 13$: $s = 40e - 13$
\end{tabular}
\end{center}
So $G^*$ is a finite point, with kinks $22 - 2 = 20$ and $74 - 34 = 40$, and $\chi = 3$.
\end{remark}

\section{The census, and open problems}\label{sec:census}

A rational that is not a finite point can be certified as such by a return of the orbit shifted in position.

\begin{lemma}[Position-shift return]\label{lem:shift}
Let $X_\nu = (\mu_\nu, y_\nu)$ be the orbit of a launch, $n_\nu$ the integer of Definition~\ref{def:TG} in the step from $X_\nu$,
and suppose that no $X_\nu$ with $\nu < k$ lies on the fold. If for some $j < k$ with $k - j$ even, $\mu_k = \mu_j$ and $y_k = y_j + m$
with $m \in \Z \setminus \{0\}$, and for $j \le i < k$
\[ n_i \ne 0 \quad\text{and}\quad \sgn y_i = \sgn n_i = (-1)^{i - j}\sgn m, \]
then the orbit never reaches the fold.
\end{lemma}

\begin{proof}
For an integer $c$ with $\sgn(y + c) = \sgn y$, $T_G(\mu, y + c) = (\mu', y' - c)$: the level $\mu'$ is unchanged and $n$ grows by
$c$. Put $c_i := (-1)^{i - j}m$, so $c_i$ has the sign of $y_i$ and of $n_i$, and $c_k = m$ as $k - j$ is even. Write $\nu \ge j$ as
$\nu = i + t(k - j)$, $j \le i < k$, $t \ge 0$. By induction on $\nu$, $X_\nu = (\mu_i, y_i + tc_i)$: since $y_i + tc_i$ has the sign of
$y_i$, the step from $X_\nu$ gives $(\mu_{i+1}, y_{i+1} - tc_i) = (\mu_{i+1}, y_{i+1} + tc_{i+1})$, which for $i + 1 = k$ is $(\mu_j,
y_j + (t + 1)m)$. The integer of that step is $n_i + tc_i \ne 0$. A state is on the fold exactly when its step has $\mu' = 0$ and
$n = 0$, so no $X_\nu$ with $\nu \ge j$ is on it, and by hypothesis none before.
\end{proof}

The census is complete for $q \le 128$: for every $G = r/q$ with $q \le 128$ even, every launch interval of the leg is followed in
rational arithmetic, split at the cut points, for up to $\max(200, 12q)$ steps, and $G$ is listed when the closed cells tile the
leg within this cap. Of the $435$ rationals with $4 \mid q$ below $\frac12$, $281$ do not tile within the cap, and none of them is a
finite point: following the midpoint of each lattice interval of Lemma~\ref{lem:tgparity}, which shares the fate of the whole
interval, Lemma~\ref{lem:shift} applies within $1768$ steps to at least two intervals of each of them (an even number, as
Lemma~\ref{lem:tgparity} requires); along these orbits the level stays bounded and the position drifts off linearly. So among the
rational $G$ with denominator at most $128$ exactly $154$ are finite points of $T_G$: $87$ in $[\frac14,
\frac12)$, of which $29$ are not in range, $67$ below $\frac14$, and none above $\frac12$; the highest level reached by a cell is
$7$. All have $4 \mid q$, the gaps alternate, and the total kink is an odd multiple of $q/2$, as Theorem~1 requires. 
$\chi = 1$ at $99$ of them and $\chi$ takes the values $1, 3, 5, 7, 9, 11, 13, 17, 19, 33$; the number of kinked cells is
$1$ at $134$ points, $2$ at $18$ and $3$ at $2$. The sequel \cite{TGIB} sorts the $154$ points by region of the parameter line
and classifies some of them. Above $\frac12$, where there are no finite points (Proposition~\ref{prop:above}), the launches of
$(e - 1, 1)$ that never close have total length exactly $2/q$ at even denominator (Corollary~\ref{cor:twoq}; the census agrees
at all $144$ values of $G$ with $q \le 80$).

\smallskip\noindent\textbf{Problem 1.} \emph{One kinked cell.} By Theorem~1 and Corollary~\ref{cor:geom}(ii), $\chi = 1$ exactly when the kinks sum to $q/2$, i.e.\ exactly one cell is kinked and its kink is $q/2$ (a single kinked
cell can have a larger kink); this holds on the continued-fraction class of \cite{TGIB} and at most of the finite points of the
census. Is there a classification of the finite points with $\chi = 1$? Which odd $\chi$ occur?
\smallskip\noindent\textbf{Problem 2.} \emph{Bounds.} Bound the closing hits of the cells of a finite point $r/q$, and so $A_*$ (Corollary~\ref{cor:geom}(iii)), in
terms of $q$. Such a bound would make it decidable whether $r/q$ is a finite point.
The classification problems that the rooms leave open, one room up (finite points of a bottom strip with cells that climb past level
$K + 2$), on the upper strips of the scales and through the door
$(\frac16, \frac14)$, are posed in \cite{TGIB}.

\section*{Use of AI}
This paper --- its text and its proofs --- was drafted by an AI system (Claude, Anthropic) working under the author's
direction, and checked by independent AI review passes. The author takes responsibility for its content.

\end{document}